\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sharp local noise amplification for a discrete spectral-bin overlap},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Sharp local noise amplification for a discrete spectral-bin overlap}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A bounded Fourier window of relative boosts can identify a discrete cross spectral measure in exact arithmetic, yet the noise amplification of an individual spectral bin need not be comparable to its finest level spacing. We consider an explicit equispaced prior with known identical uniform marginals and orthogonal normalized vectors on a positive area operator. For fixed dimensionless boost range $T>0$ and even level count $d+1$, the optimal local deterministic error slope is
$\tfrac12\binom{d-1}{(d-1)/2}(d/T)^d(1+O_T(d^{-1/2}))$ as odd $d\to\infty$.
An odd Chebyshev polynomial on a short circular arc gives the lower bound even from the entire noisy window; interpolation at $d+1$ actual Chebyshev--Lobatto tags gives the matching prefactor. The result is uniform in an explicit small-noise range and is conditional on the stipulated discrete spectral model.
\end{abstract}

\section{Observable and discrete model}
In the null-cone quantization proposal of Chandrasekaran \cite{ch}, the finite-dimensional counting argument for a bounded causal diamond uses a clock restriction and a decomposition into area eigenspaces (Sec.~5.4, Eqs.~(5.54)--(5.56)). The relative-boost comparison is expressed as
\begin{equation}
 \omega(a^\dagger\alpha_\eta(b))=
 \int \exp\!\left(\frac{i\eta(\mathcal A'-\mathcal A)}
 {8\pi G_N\hbar}\right)\langle a|P(\dd\mathcal A')|b\rangle_\omega ,
 \label{eq:interface}
\end{equation}
where $P$ is the area spectral projection-valued measure (PVM) and $\mathcal A$ is the incoming reference area (Eq.~(7.1) of Ref.~\cite{ch}). This motivates a finite Fourier inverse problem. We impose a separate, explicit spectral prior; the proposed gravity theory does not supply the equispacing or vector freedom used below.

Fix $A_c>R>0$ and $T>0$. For odd $d=2k+1\ge1$ put $N=d+1$ and $m=k+1$. Define the levels $x_j=-1+2j/d$, $0\le j\le d$, and the positive area operator $\operatorname{diag}(A_c+Rx_j)\otimes I_2$ on $\mathbb C^N\otimes\mathbb C^2$. Use an inner product conjugate-linear in its first argument. At each level the two vector components are
\[
 a_j=\frac{(1,0)}{\sqrt N},\qquad
 b_{f,j}=\frac{(f_j,\sqrt{1-|f_j|^2})}{\sqrt N},\qquad
 |f_j|\le1,\quad \sum_{j=0}^d f_j=0.
\]
Both vectors are normalized and they are orthogonal; both known diagonal spectral laws are uniform on the same $N$ sites. Their cross weights are $f_j/N$. At each site the Gram matrix
$N^{-1}\left(\begin{smallmatrix}1&f_j\\\bar f_j&1\end{smallmatrix}\right)$ is positive semidefinite. Thus this is a genuine PVM construction, with no scalar positivity imposed on the cross weights.

Remove the known phase due to $A_c-\mathcal A$ in \eqref{eq:interface} and put $t=\eta R/(8\pi G_N\hbar)$. The observation and target are
\begin{equation}
 Y_f(t)=\frac1N\sum_{j=0}^d f_j e^{itx_j},\quad |t|\le T,\qquad
 z(f)=\frac1N\sum_{j=m}^d f_j .
 \label{eq:data}
\end{equation}
Every queried tag returns $Y_f(t)+e$ with arbitrary complex $|e|\le\delta$. Let $R_d(\delta)$ be the infimum, over all finite predetermined sets of actual tags in $[-T,T]$ and all estimators, of worst absolute target error over the above prior and admissible noise. Tag sets may depend on $d,\delta$. The exact value $Y_f(0)=0$ is known; no other moment oracle or stochastic averaging is assumed.

\begin{theorem}\label{thm:result}
For each odd $d\ge1$ the finite positive limit $A_d=\lim_{\delta\downarrow0}R_d(\delta)/\delta$ exists. Fix $T>0$. As odd $d\to\infty$, define
\[
 K_d=\frac12\binom{d-1}{(d-1)/2}\left(\frac dT\right)^d .
\]
Then $A_d=K_d(1+O_T(d^{-1/2}))$. In fact, uniformly over
\begin{equation}
 0<\delta\le\frac{1}{N(2d/T)^d},
 \label{eq:tiny}
\end{equation}
for sufficiently large odd $d$ depending only on $T$, the ratio
$R_d(\delta)/\delta=K_d(1+O_T(d^{-1/2}))$.
The lower bound holds even with access to the full noisy continuum and the upper bound uses $d+1$ actual predetermined tags. In particular,
\[
 A_d\sim \frac{(2d/T)^d}{4\sqrt{\pi(d-1)/2}},
 \qquad
 \log A_d=d\log(2d/T)-\tfrac12\log d+O_T(1).
\]
\end{theorem}

\section{Exact arc reduction and fixed-degree slope}
Set $q_j=f_j/N$, $Q(\zeta)=\sum_{j=0}^d q_j\zeta^j$, and define the linear bin functional
\[
 B(Q)=\sum_{j=m}^d [\zeta^j]Q .
\]
Then $z(f)=B(Q)$, $Q(1)=0$, and
\begin{equation}
 Y_f(t)=e^{-it}Q(e^{2it/d}).
 \label{eq:arc}
\end{equation}
The phase has modulus one, so the experiment is precisely noisy polynomial evaluation on the arc $\Gamma=\{e^{i\theta}: |\theta|\le a\}$ with $a=2T/d$, under the coefficient cap $|q_j|\le1/N$.

For fixed $d$ consider the space $X_d=\{Q:\deg Q\le d,\ Q(1)=0\}$ equipped with the arc supremum norm $\norm{Q}_\Gamma$. This is a norm by polynomial uniqueness, even if the parameter interval wraps around the circle. In finite dimension the unit ball is compact in coefficient coordinates. Set
\begin{equation}
 D_d=\max_{Q\in X_d,\ \norm{Q}_\Gamma\le1}|B(Q)| .
 \label{eq:D}
\end{equation}
It is finite and positive, since $(\zeta-1)\zeta^{m-1}$ has nonzero bin functional. A maximizer multiplied by sufficiently small $\delta$ obeys the coefficient cap; both opposite polynomials then have modulus at most $\delta$ everywhere on $\Gamma$. They give the identical zero noisy record, and their opposite targets imply risk at least $\delta D_d$.

Conversely, for any $0<\varepsilon<1$ select a finite subset of the arc with
$\max_l|Q(\zeta_l)|\ge(1-\varepsilon)\norm{Q}_\Gamma$ for all $Q\in X_d$. Such a subset follows by covering the compact unit sphere by neighborhoods on which an evaluation of modulus one at the center remains greater than $1-\varepsilon$. Each point is attained by a real tag. On the image of $X_d$ in the sampled vector space the functional $B$ has norm at most $D_d/(1-\varepsilon)$ for the supremum norm. Complex Hahn--Banach gives a linear extension to all sample vectors with the same norm: it is a weighted sum of samples whose absolute weights sum to at most $D_d/(1-\varepsilon)$. By \eqref{eq:arc} this gives an estimator with error at most $\delta D_d/(1-\varepsilon)$. Taking the infimum of these actual menus as $\varepsilon\downarrow0$ proves $A_d=D_d$. This fixed-degree argument does not specify a uniform coefficient-cap threshold; the explicit construction below will give \eqref{eq:tiny}.

\section{Paired-root estimates for the bin direction}
For any polynomial $S$ of degree at most $2k=d-1$ there is an exact telescoping identity
\begin{equation}
 B((\zeta-1)S)=[\zeta^k]S.
 \label{eq:tel}
\end{equation}
In particular $B((\zeta-1)^d)=(-1)^k C_d$ with $C_d=\binom{2k}{k}$.
For a paired product
\[
 S(\zeta)=\prod_{h=1}^k(\zeta^2-2c_h\zeta+1),\qquad 0\le c_h\le1,
\]
all coefficients of $S(-v)$ are nonnegative. Each factor of $S(-v)$ lies coefficientwise between $c_h(1+v)^2$ and $(1+v)^2$. Hence
\begin{equation}
 C_d\prod_h c_h\le|[\zeta^k]S|\le C_d,\qquad
 \norm{S}_{\rm c}:=\sum_j|[\zeta^j]S|\le 2^{d-1}.
 \label{eq:pair}
\end{equation}
If $1-c_h=O_T(d^{-2})$ uniformly, then $\prod_h c_h=1+O_T(d^{-1})$. Since $C_d\asymp 2^{d-1}/\sqrt d$ by Stirling, these identities will preserve the actual half-bin coefficient sum, rather than merely controlling a total coefficient norm.

\section{A continuum lower bound by an arc polynomial}
Take $d$ sufficiently large that $T/d\le1/4$ and let $s=\sin(T/d)$. Write $\mathcal T_d(v)=\cos(d\arccos v)$ for the first-kind Chebyshev polynomial. By its recurrence it has leading coefficient $2^{d-1}$ for $d\ge1$, and for odd $d$ its zeros are the origin and $k$ opposite pairs $\pm r_h$ with $0<r_h<1$. Thus $\mathcal T_d(v)=2^{d-1}v\prod_h(v^2-r_h^2)$. Define the genuine degree-$d$ polynomial
\begin{equation}
 P_d(\zeta)=\frac{\zeta-1}{2s^d}
 \prod_{h=1}^k\big((\zeta-1)^2+4s^2r_h^2\zeta\big).
 \label{eq:P}
\end{equation}
Using $e^{i\theta}-1=2i e^{i\theta/2}\sin(\theta/2)$ in each factor gives exactly
\[
 P_d(e^{i\theta})=i^d e^{id\theta/2}
 \mathcal T_d\!\left(\frac{\sin(\theta/2)}s\right).
\]
The Chebyshev argument is in $[-1,1]$ for $|\theta|\le a$, so $\norm{P_d}_\Gamma=1$ (equality at an endpoint). Also $P_d(1)=0$.

The paired factors in \eqref{eq:P} have $c_h=1-2s^2r_h^2\in[0,1]$. By \eqref{eq:tel}--\eqref{eq:pair}, since $1-c_h=O_T(d^{-2})$,
\[
 |B(P_d)|=\frac{C_d}{2s^d}(1+O_T(d^{-1}))
 =K_d(1+O_T(d^{-1})) .
\]
The last equality uses $s/(T/d)=1+O_T(d^{-2})$, whose inverse $d$th power is $1+O_T(d^{-1})$. The coefficient norm is submultiplicative, and \eqref{eq:pair} yields
\[
 \norm{P_d}_{\rm c}\le \frac{2^d}{2s^d}
 =\tfrac12(2d/T)^d(1+O_T(d^{-1}))\le(2d/T)^d
\]
for large enough $d$. Now for every $\delta$ in \eqref{eq:tiny}, choose the opposite polynomials $Q_\pm=\pm\delta P_d$ and vectors with
$f_{\pm,j}=\pm N\delta[\zeta^j]P_d$. The latter satisfy all caps and the exact zero sum; hence both worlds have the same positive PVM, known marginals and orthogonality. By \eqref{eq:arc} both exact signals are bounded by $\delta$ throughout the boost window. They can both produce the entire zero noisy record, with opposite targets $\pm\delta B(P_d)$. Any common output $v$ then obeys
$\max(|v-\delta B(P_d)|,|v+\delta B(P_d)|)\ge\delta |B(P_d)|$.
This proves the uniform lower bound $\delta K_d(1-O_T(d^{-1}))$ for the continuum itself, and thus for every finite menu.

\section{Matching upper bound at actual Lobatto tags}
Use the $d+1$ Chebyshev--Lobatto nodes $y_l=\cos(l\pi/d)$, $l=0,\ldots,d$, and actual tag times $t_l=T y_l$. Let $\zeta_l=e^{ia y_l}$. These are distinct arc points for large $d$. Define interpolation polynomials
\[
 L_l(\zeta)=\frac{M_l(\zeta)}{D_l},\qquad
 M_l(\zeta)=\prod_{j\ne l}(\zeta-\zeta_j),\qquad
 D_l=M_l(\zeta_l).
\]
Since any degree-$d$ polynomial is exactly reconstructed by these basis polynomials, the estimator
$\widehat z=\sum_l B(L_l)e^{it_l}\widetilde Y_l$ for the noisy data $\widetilde Y_l$ has worst error at most $\delta\sum_l|B(L_l)|$. We calculate this sum.

For the node product on the real interval,
\[
 W(y)=\prod_{l=0}^d(y-y_l)
 =\frac{(y^2-1)\mathcal T_d'(y)}{d2^{d-1}}.
\]
The zeros follow from the cosine representation and the leading coefficient from the recurrence. Differentiating that representation gives
$(1-y^2)\mathcal T_d''-y\mathcal T_d'+d^2\mathcal T_d=0$ and $\mathcal T_d'(1)=d^2$, $\mathcal T_d'(-1)=(-1)^{d-1}d^2$ by the limiting sine ratio. Hence
\[
 W'(y)=2^{1-d}\big(d\mathcal T_d(y)+y\mathcal T_d'(y)/d\big).
\]
At interior nodes $|W'(y_l)|=d2^{1-d}$; at endpoints it is twice as large. Summing the reciprocals yields $\sum_l|W'(y_l)|^{-1}=2^{d-1}$. In the arc, each chord has the exact ratio
\[
 \frac{|\zeta_l-\zeta_j|}{a|y_l-y_j|}
 =\frac{\sin u}{u},\qquad u=a|y_l-y_j|/2\le a.
\]
This lies in $[1-a^2/6,1]$ for the small arc. There are $d$ such factors for each $D_l$; their product is $1+O_T(d^{-1})$ by Bernoulli's inequality, uniformly in $l$. Therefore
\begin{equation}
 \sum_l |D_l|^{-1}=2^{d-1}a^{-d}(1+O_T(d^{-1})).
 \label{eq:den}
\end{equation}

For the numerator, since $d$ is odd, all $d+1$ nodes of the arc come in conjugate pairs with no real central point. Omitting $\zeta_l$ leaves its partner $u_l=\overline{\zeta_l}$ unpaired. Write $M_l=(\zeta-u_l)S_l$, where $S_l$ is a product of $k$ paired quadratics with $c_h=\cos\theta_h$ for $|\theta_h|\le a$. These satisfy $c_h>0$ and $1-c_h=O_T(d^{-2})$. Decompose $M_l=(\zeta-1)S_l+(1-u_l)S_l$. By \eqref{eq:tel}--\eqref{eq:pair}, the first term has bin modulus $C_d(1+O_T(d^{-1}))$, and the second contributes at most
$|1-u_l|\norm{S_l}_{\rm c}\le a2^{d-1}=C_d O_T(d^{-1/2})$.
The reverse triangle inequality and the triangle inequality give
\[
 |B(M_l)|=C_d(1+O_T(d^{-1/2}))
\]
uniformly in $l$. Pairing the roots is important: an individual-root deviation bound would not suffice to retain this prefactor.
Together with \eqref{eq:den}, this proves
\[
 \sum_l|B(L_l)|=C_d2^{d-1}a^{-d}(1+O_T(d^{-1/2}))
 =K_d(1+O_T(d^{-1/2})).
\]
Thus $R_d(\delta)\le\delta K_d(1+O_T(d^{-1/2}))$ for all $\delta>0$ and sufficiently large $d$. Combining with the lower on \eqref{eq:tiny}, then using the existence of the local slope, proves Theorem~\ref{thm:result}. The prefactor in its equivalent form follows from Stirling's formula for $C_d$.

\section{Scope and related work}
The superexponential factor in $d$ is a precise local noise slope, not a uniform risk law outside the stated tiny-noise range. The calculation is targeted to the half-bin functional and not a condition number for all amplitudes. Batenkov et al.~\cite{bdgy} derive clustered Fourier and Vandermonde singular-value bounds (Theorems~3.2 and 3.9); Batenkov and Goldman \cite{bg} quantify the cluster-cardinality dependence (Theorem~2.1 and Sec.~3). The present task differs in its scalar bin objective, deterministic pointwise complex noise, known zero sum, and growing odd degree at fixed $T$. We compute its leading multiplicative factor directly, without claiming comprehensive priority or novelty of the classical polynomial identities.

Only the stipulated uniform equispaced discrete area model is used. Neither arbitrary level positions, unknown diagonal laws, moving $T$, minimal tag count, nor a transition to large noise is settled. Our negative example changes $b_f$ while preserving its exact known marginal and normalized orthogonality. It is not the construction of two extensions of a fixed gravitational incoming state with an identical source-operator pair in \eqref{eq:interface}. Establishing such a realization under the actual theory would be an additional premise. The result does not prove physical equispacing or resolve gravitational state-extension uniqueness.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript. The companion diagnostic archive is retained by the author; the proofs are self-contained.

\end{document}